\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,needspace}
\usepackage[margin=1.03in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
 pdfauthor={Ryan Saklad},pdftitle={Which cumulants determine a causal direction?}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\cR}{\mathcal R}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\ra}{\rightarrow}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title{\vspace{-1.3em}Which cumulants determine a causal direction?}
\author{Ryan Saklad}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
\noindent
Two measured variables have a single causal arrow between them and $m$ hidden
common causes. A known rank test orients the arrow from sufficiently many
population cumulants. Could a different test use fewer?
For a finite set $\cR$ of complete cumulant orders, write $n=m+2$ and
$T_s=\sum_{r\in\cR}\max(0,r+1-s)$. The two directions are generically
separated exactly when $T_n\ge n$.
Below this threshold a ball of observations admits both arrows, with
independent non-Gaussian sources of finite support. In suitable coordinates
every point of the same ball even admits a tensor decomposition with one
loading at any prescribed position in a bounded interval. This establishes
necessity of the consecutive-order cutoff of Schkoda, Robeva and Drton.
If the opposite model may use up to $N\ge n$ sources and every common
source loads on both variables, the exact threshold becomes $T_N\ge n$.
With cancellation allowed and $N>n$, separation holds exactly when
$(n,N)=(2,3)$, covariance is observed and $T_3\ge2$.
\end{abstract}

\section{A rank test and a question about the data}\label{sec:intro}

Suppose two hidden shocks affect both $X$ and $Y$. One of $X,Y$ also
affects the other. We know the covariance matrix and every mixed moment
through degree five, including the pure moments, without any sampling
error. If someone tells us the arrow, we can generically recover the set of
directions in which the independent shocks enter the data. Can we use
that fact to find the arrow?

There is a whole ball of moment lists on which either arrow works.
Each choice of arrow can even give a \emph{unique set of directions}
there. The two answers disagree. Degree six resolves the ambiguity
generically. More selectively, orders four and six of the cumulants already
suffice. At order $r$ we observe $r+1$ entries.
Once the directions are fixed, the $n=4$ source cumulants can absorb up to
$n$ of them. We will prove that the remaining counts add across orders
and give an exact threshold for orientation.

\paragraph{Models.}
Consider the two representations
\begin{align}
 X\ra Y:\quad (X,Y)&=(1,\gamma)S_0+
       \sum_{i=1}^{m}(1,\rho_i)S_i+(0,1)S_{m+1},
       \label{eq:forward}\\
 Y\ra X:\quad (X,Y)&=(1,0)S_0+
       \sum_{i=1}^{m}(\sigma_i,1)S_i+(\delta,1)S_{m+1}.
       \label{eq:reverse}
\end{align}
The sources in each representation are mutually independent, centered,
nondegenerate, real and non-Gaussian. They can differ between representations.
The number $m\ge0$ is fixed for now. In \eqref{eq:forward} the
$\gamma,\rho_1,\ldots,\rho_m$ are pairwise distinct and $\gamma\ne0$.
In \eqref{eq:reverse} the analogous conditions hold for
$\delta,\sigma_1,\ldots,\sigma_m$. For example, subtracting $\gamma X$
from $Y$ in \eqref{eq:forward} leaves
$\sum_i(\rho_i-\gamma)S_i+S_{m+1}$. Thus $\gamma$ is the structural
coefficient, while $\rho_i$ is the \emph{total} loading in $Y$ of common
source $i$. It may vanish by cancellation. We will say explicitly when
we rule out such cancellations.

A direction is a line through the origin represented by a nonzero pair
$(a,b)$ up to common scaling. The $n=m+2$ directions are distinct. Each
model prescribes one direction, called its \emph{anchor}, namely the axis
on which the effect variable's own disturbance enters.
These are the axis-normalized representations in the CausalSmith working paper
\cite{CS,CSlean} in the linear non-Gaussian tradition
\cite{Shimizu,Shimizu11,Hoyer,Saleh}. We seek to exclude the other representation.
The unordered directions need not tell us which common loading is due to
the cause variable's own disturbance \cite{SRD,CS}.

\paragraph{Data and genericity.}
Let $\cR$ be a nonempty finite subset of $\{2,3,\ldots\}$ and
$D=\max\cR$. Assume finite absolute moments through degree $D$. For each
$r\in\cR$ observe the $r+1$ joint cumulants
\[
 y_{r,k}=\operatorname{cum}(
 \underbrace{X,\ldots,X}_{r-k},\underbrace{Y,\ldots,Y}_{k}),
 \qquad 0\le k\le r.
\]
For consecutive orders $2,\ldots,D$ these data are equivalent to the
corresponding moments, since the means are zero. For selected orders with
gaps, we ask for the cumulants themselves.

The parameters are the slopes and the selected source cumulants. A parameter
is \emph{feasible} if the slopes meet the stated restrictions and the source
cumulants are realized by laws as above. A property is \emph{generic} in
one family if it holds away from the zero set of a real polynomial in these
parameters, with some feasible point outside that zero set.
The arrows are \emph{generically separated} if, in each family, a generic
feasible parameter has no feasible opposite representation with the same
data. This excludes even exceptional rivals. For consecutive orders this is
the real information criterion of \cite{CS,CSlean}.

\begin{theorem}[Equal source counts]\label{thm:equal}
For $s\ge2$ put
\[
 d_r(s)=\max(0,r+1-s),\qquad T_s(\cR)=\sum_{r\in\cR}d_r(s).
\]
For two families with $n$ sources each, the arrows are generically separated
if and only if $T_n(\cR)\ge n$. If $T_n(\cR)<n$, a nonempty open ball in
$\prod_{r\in\cR}\R^{r+1}$ admits both arrows. One may require finite support
for every source and nonzero total loadings on both variables for every common
source. Prescribe one proper algebraic subset of each family's parameter
space. The ball can be chosen so that every point has a representation
in each family outside its prescribed subset.
\end{theorem}

\begin{corollary}[Consecutive orders]\label{cor:order}
The least separating order is
\[
 K^*(m)=m+1+\min\{s\in\mathbb N:s(s+1)/2\ge m+2\}.
\]
\end{corollary}
\begin{proof}
Through order $L$ the positive contributions to $T_n$ are
$1,\ldots,L-n+1$ if $L\ge n$, and there are none otherwise.
\end{proof}

Schkoda, Robeva and Drton \cite[Theorem~3 and p.~9]{SRD} give
this sufficient order for their rank test. The CausalSmith working paper
\cite{CS} proves generic opposite-fiber exclusion at $2m+2$ for $m\ge1$,
improving it to $2m+1$ for $m\ge3$. The archived research run \cite{CSrun}
derives the triangular sufficient order and asks for a matching real open family of
opposite representations one order earlier. The lower bound in Theorem~\ref{thm:equal} rules out
every decision rule required to succeed generically in both families.

\begin{center}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Hidden sources $m$ & 0&1&2&3&4&5&6&7&8\\
Least order $K^*(m)$ &3&4&6&7&8&10&11&12&13\\
\bottomrule
\end{tabular}
\end{center}

For a single complete order $r$, the criterion $T_n(\{r\})\ge n$
reduces to $r\ge 2n-1$. Chen et al.\
\cite[Eq.~(2), Definition~4.1 and Theorems~4.4--4.5]{Chen} give a
rank test at this threshold. Their two $k\times k$ matrices have
$k=m+2=n$ and use only cumulants of order $2k-1$. They assume that
each hidden source has nonzero total loadings on both variables.
Theorem~\ref{thm:equal} shows that no smaller order suffices alone,
even under that restriction. For four sources the least single order
is seven, yet orders four and six together give $T_4(\{4,6\})=1+3=4$.

We also allow unequal counts. Here the two models must each have
\emph{only their own axis} among the loading directions. Equivalently,
all the $\rho_i$ and $\sigma_i$ that occur are nonzero.

\begin{theorem}[A larger rival model]\label{thm:budget}
Suppose the generating model has $n\ge2$ sources and an opposite model may
use any count from $2$ to $N\ge n$. With the single-axis restriction above,
a generic generating parameter excludes every such rival exactly when
\[
                         T_N(\cR)\ \ge\ n .
\]
This holds for either generating arrow. If the inequality fails, a nonempty
open set of generating parameters admits a rival with exactly $N$ sources.
All sources in the construction can have finite support.
\end{theorem}

For consecutive orders the least separating degree is therefore
$N-1+\min\{s:s(s+1)/2\ge n\}$. With two hidden sources
and one extra slot for the rival, orders through six contribute
$T_5=1+2=3<4$. One needs order seven for generic exclusion. In this
comparison we fix the generating count and allow \emph{every} rival within
budget. A procedure that discards exceptional rivals of each count faces a
different question. Section~\ref{sec:extra} explains why allowing an
unobserved source to have zero total loading on one variable can be decisive.
Indeed, if $n\ge3$ and $N>n$, permitting this cancellation defeats
generic exclusion for every finite choice of orders.

\section{Directions forced by the data}\label{sec:rank}

For loadings $(A_j,B_j)$ and source cumulants $w_{jr}$, independence and
multilinearity give
\begin{equation}\label{eq:homogeneous}
                   y_{r,k}=\sum_{j=1}^n w_{jr} A_j^{r-k}B_j^k.
\end{equation}
These identities use only finite moments. For instance, take logarithms of
the exponential moment series as formal series truncated at degree $D$.
Independence turns products into sums, and a linear substitution acts on
each homogeneous degree separately \cite[Ch.~2]{McCullagh}. Thus an
invertible linear change of the measured variables preserves all the data
comparisons, even for orders with gaps. More explicitly,
\[
 \kappa_r(aX+bY)=\sum_{k=0}^r\binom rk a^{r-k}b^k y_{r,k}.
\]
The $r+1$ projections $(a,b)=(1,0),(1,1),\ldots,(1,r)$ determine the
entries by interpolation. For finite source laws the left side is also the
ordinary $r$th derivative at zero of the log moment generating function.

\paragraph{A common coordinate system.}
Use measured variables $(X+Y,Y)$. A loading $(a,b)$ becomes
$(A,B)=(a+b,b)$. When $A\ne0$, put
\[
                     t=B/A,\qquad c_r=A^r w_r .
\]
The two anchors now have finite coordinates $1$ and $0$. The observations
in this chart, still denoted $y$, are
\begin{equation}\label{eq:observe}
                 F(t,c)_{r,k}=\sum_{j=1}^n c_{jr} t_j^k .
\end{equation}
A chart source at node $t$ has loading $(1-t,t)$ in the original
coordinates. In the forward model normalize an ordinary node by
multiplying its source by $1-t$ and using slope $t/(1-t)$.
In the reverse model multiply by $t$ and use slope $(1-t)/t$.
The respective anchor already has the required scale. Off the two axes
both factors are nonzero. These rational changes have rational inverses
on their domains and preserve the conditions on the source laws. The role
of the direct source can be assigned to any ordinary node off the axes.
The upper argument will keep the homogeneous form \eqref{eq:homogeneous}
so that no rival is lost at $A=0$.

\begin{lemma}[Forced support]\label{lem:forced}
Suppose the generating family has $n$ directions and $T_N(\cR)\ge n$.
Generically, every representation of its data using at most $N$ directions
contains all the generating directions.
\end{lemma}
\begin{proof}
Write $q(A,B)=\sum_{k=0}^N q_k A^{N-k} B^k$. For each $r\in\cR$ with
$r\ge N$ and $0\le i\le r-N$ form
\begin{equation}\label{eq:annihilate}
 \sum_{k=0}^N q_k y_{r,i+k}
   =\sum_{j=1}^n
 \underbrace{w_{jr} A_j^{r-N-i}B_j^i}_{W_{(r,i),j}}q(A_j,B_j).
\end{equation}
There are $T_N$ rows. This is the annihilating-filter calculation of
Prony's method \cite[Remark~2.4]{Plonka}, stacked across orders as in
\cite{SRD,CSrun}. The $n$ columns of $W$ are generically independent.
To see this, fix distinct finite nodes including the required anchor and
avoiding the other axis. Assign the columns to disjoint groups $J_r$
of size at most $d_r(N)$, using every column once. In the common chart
try $c_{jr}=1$ for $j\in J_r$ and zero otherwise. The first $\card{J_r}$
rows in each used order give a block Vandermonde matrix, invertible by
distinctness. With chart-normalized nodes $W$ has entries $c_{jr}t_j^i$.
Returning to the original source scales only multiplies its columns by
nonzero factors.

The trial weights witness a nonzero polynomial minor. They need not be
feasible. A nonzero polynomial cannot vanish throughout a nonempty open
set, and Lemma~\ref{lem:interior} below supplies such a feasible set.
At fixed slopes this proves the existence of a feasible witness. In
homogeneous coordinates the minor is polynomial also in the original
slopes, as required by the genericity definition.

Take $q$ to be the product of the linear equations of all rival
directions, multiplying by a power of $A$ if needed to reach degree $N$.
The left side of \eqref{eq:annihilate} vanishes by the rival representation.
Independence of the columns forces $q(A_j,B_j)=0$ for every true direction.
Generically $A_j\ne0$, so a rival factor vanishes at each true direction.
\end{proof}

For equal counts, containment is equality. Generically the true directions
avoid the opposite anchor, proving the upper half of
Theorem~\ref{thm:equal}. For unequal counts the rival would contain the
true axis in addition to its own. This proves the upper half of
Theorem~\ref{thm:budget}.

\paragraph{How far one can get with a known arrow.}
The same calculation covers prescribed directions. If the rival must
contain a specified subset of the true directions, $q$ already vanishes
on that subset. In \eqref{eq:annihilate} it suffices to have as many rows
as remaining columns. The block argument applies to just those columns.

For a single proposed anchor $b$ there is a concrete recovery method.
Form the $T_n$ by $n$ matrix
\begin{equation}\label{eq:projected}
       (H_b)_{(r,i),k}=y_{r,i+k+1}-b\,y_{r,i+k},\qquad 0\le k<n,
\end{equation}
with the rows in \eqref{eq:annihilate} for $N=n$. The contribution of
direction $j$ is a column of $W$ times $B_j-bA_j$ times the row
$(A_j^{n-1-k}B_j^k)_{k=0}^{n-1}$. The anchor term disappears. If $b$ is
the true anchor and $T_n\ge n-1$, the other $n-1$ columns are generically
independent by the same block argument. Their evaluation rows are independent
by interpolation. Consequently $H_b$ has rank $n-1$ and its kernel gives,
up to scale, the degree-$(n-1)$ form vanishing on the remaining directions.
Every representation with anchor $b$ and $n$ distinct directions supplies
such a form. Hence it has the same support. This is the determinant-root
method of \cite[Theorem~4]{SRD} applied to selected orders.

\begin{corollary}[Two recoverable supports]\label{cor:twin}
If $T_n=n-1$, a nonempty open set of observations admits both arrows.
For each of those observations the support of $n$ distinct directions
is uniquely determined once the arrow is specified. The two supports
are different.
\end{corollary}
\begin{proof}
In Theorem~\ref{thm:equal} remove the exceptional parameters for the
prescribed-direction test on each side. Every competing support with the
same anchor must then contain the original support and thus equal it.
The two constructed supports differ because each contains only its own
axis. Equivalently, a nonzero $(n-1)$-row minor of $H_b$ for each anchor
can be required simultaneously, since their product cannot vanish on
a ball.
\end{proof}

For $m=2$ the data through order five give $T_4=1+2=3$.
For $\cR=\{4,6\}$ the count is $1+3=4$, explaining the example in the
introduction.

\section{Real source laws and open ambiguity}\label{sec:overlap}

An algebraic image of full dimension need not contain any particular real
observation. We will build a single open set of observations common to many
prescribed directions. First we need room to vary the weights independently
across orders while keeping genuine source laws.

\begin{lemma}[Interior at Gaussian moments]\label{lem:interior}
For every $v>0$ the vector with variance $v$ and cumulants zero in orders
$3,\ldots,D$ lies in the interior of the cumulant vectors through $D$ of
centered, nondegenerate laws on at most $D+1$ points. The same holds on projection
to any selected orders.
\end{lemma}
\begin{proof}
Use Gauss quadrature \cite[\S3.5(v)]{DLMF} for the centered normal law of
variance $v$, with $D+1$ nodes. For completeness, the monic polynomial
of degree $D+1$ orthogonal to lower degrees exists by positive definiteness
of the polynomial inner product. It has $D+1$ distinct real zeros. Otherwise
multiplying it by the product of the factors at its sign changes would
give a nonzero polynomial of fixed sign with integral zero. Divide any
polynomial of degree at most $2D+1$ by this orthogonal polynomial. The
quotient term integrates to zero and the remainder can be interpolated at
the nodes. This gives a quadrature rule whose weights are positive, since
the weight of any node is the integral of the square of its Lagrange basis
polynomial.

These weights match the Gaussian moments through degree $D$, but their
law has finite support. The Vandermonde map from weights to moments
of orders $0,\ldots,D$ is invertible. Holding mass and mean fixed, small
changes in the remaining moments therefore preserve positivity. Cumulants
of orders $2,\ldots,D$ are a triangular polynomial change of coordinates
with diagonal one. Indeed, writing $m_d$ for a moment and $\kappa_d$
for a cumulant, the formal identity $M'=K'M$ for the exponential moment
series $M$ and $K=\log M$ gives
\[
         m_0=1,\qquad
         m_{d+1}=\sum_{k=0}^d\binom{d}{k}\kappa_{k+1}m_{d-k}.
\]
Projection onto selected orders is open. For laws with exponential moments
near zero, including finite laws, see also the formal proofs of this
recursion, scaling and additivity in \cite{PaperLib}.
\end{proof}

This lemma is also a consequence of the classical moment-cone argument.
A Gaussian integrates every nonzero nonnegative polynomial strictly
positively, giving an interior moment vector
\cite[Lemmas~7--8 and Proposition~9]{diDio1}.
The atomic bound follows from the Richter--Rogosinski theorem
\cite[Theorem~19 and historical discussion]{diDio2}.
See also Bayer and Teichmann \cite[proof of Theorem~1]{BT}
and the existing formal proofs of moment matching and quadrature
\cite{DM}. Tan's formalization \cite{CSinterior} gives
nonempty cumulant interior from positive atomic weights. Tan also constructs
non-Gaussian laws matching a standard Gaussian to any finite order
\cite{CSnear}. For adding directions we use both features together,
taking the specified variance-only vectors in the finite-support interior.
Positive variance excludes point masses, and no nondegenerate Gaussian has
finite support. Product probability spaces realize the chosen source laws
independently.

\begin{lemma}[Holding one position fixed]\label{lem:jac}
Fix $s$ distinct real nodes $t_1,\ldots,t_s$, one designated as the anchor,
and let $F$ be \eqref{eq:observe} with $s$ summands. Suppose that among
the other nodes at least $T_s(\cR)$ are available. Assign disjoint blocks
$J_r$ of $d_r(s)$ available nodes to the retained orders.
Then the derivative of $F$ in all coefficients and all non-anchor nodes
is onto for coefficients in a dense open set. It suffices to vary the
coefficients of the available nodes in orders with $d_r(s)>0$ to reach
this set, whatever the remaining coefficients.
\end{lemma}
\begin{proof}
Use just the node derivatives indexed by the blocks, together with all
coefficient derivatives. In every positive block order set the coefficients
of available nodes to the indicators of membership in $J_r$.
A linear dependence among output rows has multipliers $\lambda_{r,k}$.
Write
\[
                  p_r(z)=\sum_{k=0}^r\lambda_{r,k}z^k .
\]
The derivative with respect to $c_{jr}$ gives $p_r(t_j)=0$ for all $j$.
Whenever $d_r(s)=0$, already $s>r$ and $p_r$ vanishes identically.
The derivative with respect to node $t_j$ gives
$\sum_r c_{jr}p'_r(t_j)=0$. Hence $p'_r(t_j)=0$ on $J_r$.
Counting multiplicities now gives at least $s+d_r(s)>r$ roots in every
remaining order. All $p_r$ vanish identically. A maximal minor is thus
nonzero at the indicator assignment, and is polynomial in the permitted
coefficients. Its nonvanishing locus is dense and open.
\end{proof}

The double-root calculation is a confluent Vandermonde argument, familiar
from Prony systems \cite[Lemma~4.2]{BY}. CausalSmith also uses a Jacobian
at higher orders to compute the dimension of the exceptional locus
\cite{CS,CSrun}. Here we spend the available node derivatives separately
across orders and obtain surjectivity with one prescribed node.

\Needspace{8\baselineskip}
\begin{proposition}[Uniform choice of a node]\label{prop:interval}
Suppose $T_n(\cR)<n$. Let $U$ be any nonempty open set of joint coefficient
arrays $(c_{jr})$ in the common chart, and fix $M>0$. There exists a
nonempty open set $V$ of observation arrays such that for every $y\in V$
and every $b\in[-M,M]$, the equation $F(t,c)=y$ has a solution with
\[
             c\in U,\quad t_1=b,\quad |t_j|>M\ \ (2\le j\le n),
              \qquad t_i\ne t_j\ \ (i\ne j).
\]
\end{proposition}
\begin{proof}
Start with $t_1=0$ and all other nodes distinct and nonzero.
Lemma~\ref{lem:jac} gives a coefficient array in $U$ where
\[
                             (t,c)\longmapsto(t_1,F(t,c))
\]
has surjective derivative. Indeed a variation in $t_1$ can be followed
by an arbitrary correction to the observations with $t_1$ fixed.
Shrink the parameter neighbourhood so the same derivative minor stays
nonzero, the nodes remain distinct, $c\in U$ and $|t_j|>\eta>0$ for
$j\ge2$.

\Needspace{3\baselineskip}
The submersion theorem \cite[Theorem~4.12 and Proposition~4.28]{Lee} gives a product
$(-\epsilon,\epsilon)\times V_0$ in the image, with $V_0$ nonempty open.
The order of the quantifiers comes from this product.

Choose $L>0$ with $M/L<\min(\epsilon,\eta)$. Multiplying all nodes
by $L$ leaves the coefficients untouched and multiplies coordinate
$(r,k)$ of the data by $L^k$. This invertible diagonal transformation
takes $V_0$ to the required open set $V$. For an anchor $b$ start with
$b/L$. All non-anchor nodes finish outside $[-M,M]$.
\end{proof}

\begin{proof}[Proof of the lower half of Theorem~\ref{thm:equal}]
Use $M=1$ and let $U$ be a product of feasible open regions from
Lemma~\ref{lem:interior}. Take $b=1$ and $b=0$ in
Proposition~\ref{prop:interval}. The inverse changes of coordinates from
Section~\ref{sec:rank} give the required feasible arrows, with every
ordinary loading off both axes. An invertible linear transformation of the
observations takes the common open set back to the original variables,
where it contains a ball.

To include separate algebraic exceptions, work in the regular
neighbourhood used in the proof, after dilation. On each fixed-anchor
slice the map to the observations is a submersion, hence open.
Indeed the displayed derivative is onto precisely when the derivative
restricted to variations holding $t_1$ fixed is onto the observation space.
For each of $b=0,1$ the parameter slice has its ordinary Euclidean
coordinates given by the free nodes and coefficients. The normalization
to the prescribed model is a local diffeomorphism in those coordinates.
Deleting a proper polynomial zero set in the model therefore leaves an
open dense subset of the slice. Its image contains an open dense subset
of $V$, since the preimage of every nonempty relatively open part of $V$
is nonempty open in the slice. The two such open dense subsets intersect
in a nonempty open set. This proves the asserted simultaneous exclusion
of exceptions. In particular a generic rule cannot label the same
observation correctly in both families.
\end{proof}

\section{Allowing the opposite model more sources}\label{sec:extra}

When $N>n$, an open set of generating parameters need no longer map onto
an open set in the observation space. We will construct an observation
of the smaller model that lies in the interior of the larger model's
image. The only difficult order for adding sources with vanishing higher
cumulants is the covariance. It requires strictly positive weights.

\Needspace{7\baselineskip}
\begin{lemma}[Positive covariance weights]\label{lem:variance}
For $2\le n<N$ there are two sets of distinct real nodes of sizes $n$
and $N$, respectively, with positive weights and the same weighted sum
of $v(z)=(1,z,z^2)$. They share $n-1$ nodes off both axes.
Only the first contains $1$, and only the second contains $0$.
\end{lemma}
\begin{proof}
Take $2$ as the smallest of $n-1$ distinct common nodes. For each added $x\in(1,2)$,
quadratic interpolation \cite[\S3.3(i)]{DLMF} gives
\[
 v(1)+\frac{x-1}{2(2-x)}v(2)
     =\frac{x-1}{2x}v(0)+\frac{1}{x(2-x)}v(x).
\]
All displayed coefficients are positive. Sum over $N-n$ distinct
choices of $x$ and add unit weight at every common node on both sides.
\end{proof}

\begin{proof}[Proof of the lower half of Theorem~\ref{thm:budget}]
The case $N=n$ follows from Theorem~\ref{thm:equal}. Suppose $N>n$ and
$T_N<n$. By symmetry take the generating anchor to be $1$. Use the nodes
and variances from Lemma~\ref{lem:variance}. Start with all higher-order
source cumulants zero. By Lemma~\ref{lem:interior} these arrays are interior
feasible points in both models. At the $n-1$ common nodes perturb the
selected higher cumulants, keeping them identical across models. Their
variances need not agree. The two observation arrays remain identical,
and every sufficiently small perturbation remains feasible.

Since $N\ge3$, the order-two block uses no node derivatives, even when
covariance is observed. For the $N$-node representation there are therefore
enough common nodes to apply Lemma~\ref{lem:jac} by varying only their
higher cumulants. Choose a small perturbation that makes this representation
regular with the anchor $0$ fixed. The larger model now covers a neighbourhood
of the common observation, with parameters in its feasible interior and
with all non-anchor nodes off the axes. The inverse image of that neighbourhood
in the generating family contains the constructed point and an open
neighbourhood of it. Normalizing as in Section~\ref{sec:rank} gives the
claim in the original parameter coordinates.
\end{proof}

\begin{proposition}[Allowing cancellation]\label{prop:cancellation}
Suppose hidden sources may have zero total loading on one variable. With
$n\ge2$ generating sources and an opposite model of at most $N\ge n$
sources, generic exclusion holds exactly when $T_N(\cR)\ge n$ and
\[
      N=n \quad\text{or}\quad
      (n,N)=(2,3)\ \text{and}\ 2\in\cR.
\]
Whenever exclusion fails, there is a nonempty open set of generating
parameters with opposite representations using exactly $N$ sources.
All sources in these constructions can have finite support.
\end{proposition}
\begin{proof}
Theorems~\ref{thm:equal} and~\ref{thm:budget} cover $N=n$ and $T_N<n$.
Take $N>n$ and $T_N\ge n$. The generating directions generically
include $1$ and avoid $0$, and by Lemma~\ref{lem:forced} every matching
opponent must retain all these directions. Its own anchor $0$ requires an
additional slot.

Suppose $n=2$, $N=3$ and order two is observed. Write $1,t$ for the old
nodes. We may assume both are finite. The only possible opposing support
is $1,t,0$. Since $v(1),v(t),v(0)$ are independent, matching the covariance
forces zero variance at $0$, which is impossible. This is the zero-residual
case of node insertion in interpolatory quadrature
\cite[after Theorem~2]{Bos}. Here we require strictly positive variances.

In the other cases, start with distinct finite old nodes avoiding $0$
and with source lists in the feasible interior of Lemma~\ref{lem:interior}.
In the opposite model keep the old nodes, assigning $1$ to a hidden
source and an ordinary off-axis node to the direct role. Every new
source will have positive variance with its higher cumulants zero through
$D$. If order two is omitted, adding $0$ already suffices.

With order two observed, use the covariance-span argument of Wang and
Seigal \cite[Theorem~1.5 and Proposition~2.6]{Wang}. They move Gaussian
variance between directions to obtain equality of distributions for
certain independent component models. Here we vary variances locally in
finite-support laws and match the retained orders. If $n\ge3$, three
distinct old nodes give three independent vectors $v(z)$. Insert $0$ with
variance $\epsilon$ and adjust the old variances to cancel
$\epsilon v(0)$, leaving higher cumulants fixed. The corrections tend to
zero with $\epsilon$.

It remains to treat $n=2$ and $N\ge4$. Set $f(x)=(x-1)(x-t)$, so
$f(0)=t\ne0$. Choose a real $s$ with $f(s)$ of opposite sign to $t$.
If $t>0$ take $s$ strictly between the roots. If $t<0$ take $s>1$.
The coefficient vector of $f$ annihilates the plane spanned by $v(1),v(t)$.
Thus
\[
                   |f(s)|\,v(0)+|f(0)|\,v(s)
                     \in\operatorname{span}\{v(1),v(t)\}.
\]
Insert $0,s$ with variances $\epsilon|f(s)|,\epsilon|f(0)|$.
The old variances can again absorb the correction.

Take $\epsilon>0$ sufficiently small to stay in the feasible interior.
The resulting rival has at least three distinct directions. Until it has
$N$, insert a source at any unused finite node and absorb a sufficiently
small variance on three current nodes as above. This works at every
generating point of the indicated open region. The laws may depend on the
truncation order.
\end{proof}

\Needspace{14\baselineskip}
\section{What the threshold measures}\label{sec:context}

\paragraph{A causal distinction.}
Results on latent linear models ask several different questions. Work on
overcomplete independent component analysis considers recovery of mixing
directions from a distribution \cite{Wang}, while latent-variable LiNGAM
theory characterizes identifiable causal orderings and sets of compatible
effects \cite{Hoyer,Saleh}. Algebraic and cumulant methods for causal
discovery include high-dimensional and confounded non-Gaussian discovery
\cite{WD20,WD23}, multi-trek separation on cumulant subtensors \cite{RS},
one-component and asymmetry criteria \cite{Cai,Chen24}, the rank tests of
Schkoda, Robeva and Drton \cite{SRD} and Chen et al.\ \cite{Chen},
and extensions to cyclic, dependent-latent and sparse models
\cite{Drton25,Cyclic,Dependent,Sparse}. Work on identifying an effect also has
to distinguish the relevant coefficient \cite{Tram24,Tram25}.
In particular, Tramontano et al.\ \cite[Theorem~3.6]{Tram25} show that
third-order information is insufficient for one latent in their proxy
graph. The present lower bound concerns the direction itself with just
two measured variables. It allows correlated measured variables but
requires independent sources. It does not address feedback, estimation
from samples, or numerical stability near a vanishing minor.

\paragraph{An algebraic distinction.}
The array \eqref{eq:observe} represents the binary forms
$\sum_j c_{jr}(\xi+t_j\zeta)^r$ at several degrees. Equations
\eqref{eq:annihilate} are the classical apolarity equations for
a common set of linear forms. See \cite{AGMO,GJM} for simultaneous
decompositions and \cite{CCO,ADZ} for allowable summands and real
decompositions of single binary forms.
There is even a pre-existing dimension calculation for the fixed-anchor
problem over the complex numbers. Remove the anchor by taking first
differences $y_{r,k+1}-b\,y_{r,k}$ as in \eqref{eq:projected}.
The remaining $n-1$ summands have degrees $r-1$ and arbitrary coefficients
on the open chart where $t_j\ne b$. Their projective closure is the
$(n-2)$-secant variety of the rational normal scroll of degrees $r-1$,
in the indexing of Ciliberto and Russo
\cite[Proposition~1.14]{CR}. Indeed each single summand is a point on
the scroll, obtained by choosing a common node and one scalar per degree.
Substituting $k=n-2$ and $a_r=r-1$ in their formula gives codimension
$\max(0,T_n-(n-1))$. The omitted anchor coefficient in each degree
recovers the free kernel of the difference map.

For a single order $2n-2$, prescribing one of $n$ nodes also has a
classical positive analogue in Gaussian quadrature
\cite[Theorem~1.4 and preceding discussion]{BKR}. Several simultaneous
quadrature rules can share nodes through multiple orthogonality
\cite[\S1.2]{LVA}. Proposition~\ref{prop:interval} allows different
degrees and arbitrary open constraints on the full coefficient array
in one affine chart. Its product of real neighbourhoods is what turns a
dimension calculation into ambiguity among feasible causal models.

\paragraph{A statistical distinction.}
The upper result is an exact population theorem. For equal counts, full column rank of
$H_b$ excludes the proposed anchor $b$ throughout a neighbourhood of the
observation, by continuity of a nonzero minor. There is
no uniform lower bound on its magnitude here. The lower result for equal
counts has a different kind of stability. One can perturb \emph{all}
retained observable coordinates within a ball and keep both explanations.

\paragraph{Formal scope.}
The Lean proofs cover the two thresholds in original loading coordinates,
the least consecutive order, cancellation, open ambiguity and support
recovery. They use proper polynomial exceptions for the generating model
and retain every permitted opponent, including directions outside the
finite chart. They construct positive atomic laws and verify the joint
cumulants of their product via all linear projections. The formal proof
of Lemma~\ref{lem:interior} uses convex separation and Carath\'eodory's
theorem. The threshold also holds formally for any larger source region
closed under nonzero rescaling with positive observed variances. The
application to general laws uses the finite-moment calculation in
Section~\ref{sec:rank}. The comparison with complex secant dimensions
is separate from the formal proofs.

\section*{Acknowledgments and use of AI}
Tan and Syrgkanis \cite{Tan} describe the CausalSmith framework.
We use the model of its working paper \cite{CS}. The archived run
\cite{CSrun} records both the sufficient triangular formula and the
lower-bound question. The rank test and its consecutive cutoff are due to
Schkoda, Robeva and Drton \cite{SRD}. Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed to the
literature search, the submersion proof, the extension to unequal
counts, manuscript drafting, and Lean formalization under the author's
direction.


\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{.21em}

\bibitem{AGMO}
E.~Angelini, F.~Galuppi, M.~Mella and G.~Ottaviani.
On the number of Waring decompositions for a generic polynomial vector.
\arx{1601.01869}, 2016.

\bibitem{ADZ}
M.~Ansola, A.~D\'iaz-Cano and M.~A.~Zurro.
\href{https://doi.org/10.1016/j.jsc.2021.03.001}{Semialgebraic sets and real binary forms decompositions}.
\emph{Journal of Symbolic Computation}, 2021.

\bibitem{BY}
D.~Batenkov and Y.~Yomdin.
On the accuracy of solving confluent Prony systems.
\arx{1106.1137v3}, 2012.

\bibitem{BT}
C.~Bayer and J.~Teichmann.
The proof of Tchakaloff's theorem.
\arx{math/0502473}, 2005.

\bibitem{Bos}
L.~M.~M. van den Bos and B.~Sanderse.
\href{https://doi.org/10.1016/j.cam.2021.113430}{A geometrical interpretation of the addition of nodes to an interpolatory quadrature rule while preserving positive weights}.
\emph{Journal of Computational and Applied Mathematics} 391, 113430, 2021.
See also \arx{1902.07477}.

\bibitem{BKR}
G.~Blekherman, M.~Kummer, C.~Riener, M.~Schweighofer and C.~Vinzant.
\href{https://doi.org/10.5802/ahl.62}{Generalized eigenvalue methods for Gaussian quadrature rules}.
\emph{Annales Henri Lebesgue} 3, 2020.

\bibitem{Dependent}
M.~Cai, P.~Gao and H.~Hara.
Causal discovery for linear DAGs with dependent latent variables via higher-order cumulants.
\arx{2510.14780}, 2025.

\bibitem{Sparse}
M.~Cai and H.~Hara.
Learning sparsest linear causal DAGs with latent confounders via higher-order cumulants.
\arx{2607.05984}, 2026.

\bibitem{Cai}
R.~Cai, Z.~Huang, W.~Chen, Z.~Hao and K.~Zhang.
\href{https://proceedings.mlr.press/v202/cai23a.html}{Causal discovery with latent confounders based on higher-order cumulants}.
\emph{ICML}, PMLR 202, pp.~3380--3407, 2023.

\bibitem{CCO}
E.~Carlini, M.~V.~Catalisano and A.~Oneto.
Waring loci and the Strassen conjecture.
\arx{1605.00384}, 2016.

\bibitem{CS}
CausalSmith.
\href{https://doi.org/10.5281/zenodo.22882604}{Generic separation of axis-normalized latent-source representations by higher-order cumulants}.
\href{https://causalsmith.org/papers/eid_lingam_direction_min_order_v1_truncated_cumulant_minimality/}{CausalSmith working paper CSWP-2026-005}, version 2, August 2026.

\bibitem{CSrun}
CausalSmith.
\href{https://huggingface.co/datasets/jytan12/causalsmith-runs/blob/e81c31bc0573e25405e95d711b481c8e54b87783/accepted/eid_lingam_direction_min_order_v1_truncated_cumulant_minimality.tar.zst}{Research archive for CSWP-2026-005}, 2026.

\bibitem{Chen24}
W.~Chen, Z.~Huang, R.~Cai, Z.~Hao and K.~Zhang.
\href{https://doi.org/10.1609/aaai.v38i18.30017}{Identification of causal structure with latent variables based on higher order cumulants}.
\emph{AAAI} 38(18), pp.~20353--20361, 2024.

\bibitem{Chen}
W.~Chen, L.~Peng, Z.~Huang, H.~Dai, Z.~Hao, R.~Cai and K.~Zhang.
Identification of causal direction under an arbitrary number of latent confounders.
\arx{2510.22711}, 2025.

\bibitem{Cyclic}
W.~Chen, T.~Yan, L.~Peng, Z.~Huang, R.~Cai and K.~Zhang.
\href{https://openreview.net/forum?id=ssYeoL4ksl}{Identification of causal relationships in linear cyclic models with latent variables}.
OpenReview manuscript, ICLR 2026 submission.

\bibitem{CR}
C.~Ciliberto and F.~Russo.
Varieties with minimal secant degree and linear systems of maximal dimension on surfaces.
\arx{math/0406494}, 2004.

\bibitem{diDio1}
P.~J.~di Dio and K.~Schm\"udgen.
The multidimensional truncated moment problem: Atoms, determinacy, and core variety.
\arx{1703.01497}, 2017.

\bibitem{diDio2}
P.~J.~di Dio and K.~Schm\"udgen.
The multidimensional truncated moment problem: The moment cone.
\arx{1809.00584}, 2018.

\bibitem{DM}
Google DeepMind.
\href{https://github.com/google-deepmind/formal-papers-2026/blob/f9d1bd914e884d4f49573abc7aa3f2ba82fec413/arxiv/2606.21391/Papers/arxiv_2606_21391/RichterTchakaloff.lean#L311-L319}{Finite Richter--Tchakaloff representation}
and
\href{https://github.com/google-deepmind/formal-papers-2026/blob/f9d1bd914e884d4f49573abc7aa3f2ba82fec413/arxiv/2604.19061/Papers/arxiv_2604_19061/GaussHermite.lean#L206-L217}{positive Gauss--Hermite weights and exactness}.
Lean formalizations for D.~Henrion, M.~Kru\v{z}\'ik and S.~Weis,
\arx{2606.21391}, and T.~Wadayama and T.~Takahashi, \arx{2604.19061}.
Google DeepMind, 2026.

\bibitem{Drton25}
M.~Drton, M.~Garrote-L\'opez, N.~Nikov, E.~Robeva and Y.~S.~Wang.
\href{https://proceedings.mlr.press/v286/drton25a.html}{Causal discovery for linear non-Gaussian models with disjoint cycles}.
\emph{UAI}, PMLR 286, pp.~1064--1083, 2025.

\bibitem{GJM}
M.~Ga\l{}\k{a}zka, J.~Jung and H.~Moon.
Simultaneous Waring problems for binary forms and the geometry of rational curves.
\arx{2611.32267}, 2026.

\bibitem{Hoyer}
P.~O.~Hoyer, S.~Shimizu, A.~J.~Kerminen and M.~Palviainen.
\href{https://doi.org/10.1016/j.ijar.2008.02.006}{Estimation of causal effects using linear non-Gaussian causal models with hidden variables}.
\emph{International Journal of Approximate Reasoning} 49, pp.~362--378, 2008.

\bibitem{Lee}
J.~M.~Lee.
\href{https://doi.org/10.1007/978-1-4419-9982-5_4}{Introduction to Smooth Manifolds}.
Second edition, Springer, 2013, Chapter 4.

\bibitem{LVA}
D.~S.~Lubinsky and W.~Van Assche.
Simultaneous Gaussian quadrature for Angelesco systems.
\arx{1603.06069}, 2016.

\bibitem{McCullagh}
P.~McCullagh.
\emph{Tensor Methods in Statistics}.
Chapman and Hall, 1987.

\bibitem{PaperLib}
Google DeepMind.
\href{https://github.com/google-deepmind/formal-papers/blob/v4.36.0/PaperLib/Probability/Moments/Cumulant.lean#L327-L328}{Scaling},
\href{https://github.com/google-deepmind/formal-papers/blob/v4.36.0/PaperLib/Probability/Moments/Cumulant.lean#L402-L404}{independent sums},
\href{https://github.com/google-deepmind/formal-papers/blob/v4.36.0/PaperLib/Probability/Moments/Cumulant.lean#L453-L457}{the moment--cumulant recursion}
and
\href{https://github.com/google-deepmind/formal-papers/blob/v4.36.0/PaperLib/Probability/Moments/RichterTchakaloff.lean#L257-L265}{finite atomic representation}.
PaperLib, version 4.36.0, 2026.

\bibitem{Plonka}
G.~Plonka and M.~Tasche.
\href{https://doi.org/10.1002/gamm.201410011}{Prony methods for recovery of structured functions}.
\emph{GAMM-Mitteilungen} 37, pp.~239--258, 2014.
\href{https://num.math.uni-goettingen.de/~plonka/pdfs/gamm-tma-pl-ta-rev1.pdf#page=6}{Author manuscript}.

\bibitem{RS}
E.~Robeva and J.-B.~Seby.
\href{https://doi.org/10.1137/20M1316470}{Multi-trek separation in linear structural equation models}.
\emph{SIAM Journal on Applied Algebra and Geometry} 5(2), pp.~278--303, 2021.

\bibitem{Saleh}
S.~Salehkaleybar, A.~Ghassami, N.~Kiyavash and K.~Zhang.
\href{https://jmlr.org/papers/v21/19-260.html}{Learning linear non-Gaussian causal models in the presence of latent variables}.
\emph{Journal of Machine Learning Research} 21(39), pp.~1--24, 2020.

\bibitem{SRD}
D.~Schkoda, E.~Robeva and M.~Drton.
Causal discovery of linear non-Gaussian causal models with unobserved confounding.
\arx{2408.04907}, 2024.

\bibitem{Shimizu}
S.~Shimizu, P.~O.~Hoyer, A.~Hyv\"arinen and A.~Kerminen.
\href{https://www.jmlr.org/papers/v7/shimizu06a.html}{A linear non-Gaussian acyclic model for causal discovery}.
\emph{Journal of Machine Learning Research} 7, pp.~2003--2030, 2006.

\bibitem{Shimizu11}
S.~Shimizu, T.~Inazumi, Y.~Sogawa, A.~Hyv\"arinen, Y.~Kawahara, T.~Washio, P.~O.~Hoyer and K.~Bollen.
\href{https://www.jmlr.org/papers/v12/shimizu11a.html}{DirectLiNGAM: A direct method for learning a linear non-Gaussian structural equation model}.
\emph{Journal of Machine Learning Research} 12, pp.~1225--1248, 2011.

\bibitem{CSnear}
J.~Tan.
\href{https://github.com/Jiyuan-Tan/CausalSmith/blob/cf971ab5b76aa4202073c54a22a20c810a886aff/Causalean/Stat/MomentProblems/GaussianPerturbation/Main.lean#L29-L49}{Non-Gaussian laws near the Gaussian with finitely many matching moments}.
Causalean, 2026.

\bibitem{CSlean}
J.~Tan.
\href{https://github.com/Jiyuan-Tan/CausalSmith/blob/cf971ab5b76aa4202073c54a22a20c810a886aff/CausalSmith/CausalSmith/ExactID/EID_LingamDirectionMinOrderV1_Research/Basic/Cumulants.lean#L139}{Feasible real source region},
\href{https://github.com/Jiyuan-Tan/CausalSmith/blob/cf971ab5b76aa4202073c54a22a20c810a886aff/CausalSmith/CausalSmith/ExactID/EID_LingamDirectionMinOrderV1_Research/Selector.lean#L447-L465}{generic separation and information order},
\href{https://github.com/Jiyuan-Tan/CausalSmith/blob/cf971ab5b76aa4202073c54a22a20c810a886aff/CausalSmith/CausalSmith/ExactID/EID_LingamDirectionMinOrderV1_Research/TInfoOrder.lean#L23}{improved order bound},
\href{https://github.com/Jiyuan-Tan/CausalSmith/blob/cf971ab5b76aa4202073c54a22a20c810a886aff/CausalSmith/CausalSmith/ExactID/EID_LingamDirectionMinOrderV1_Research/TGenericSeparation.lean#L33}{earlier upper bound}, and
\href{https://github.com/Jiyuan-Tan/CausalSmith/blob/cf971ab5b76aa4202073c54a22a20c810a886aff/CausalSmith/CausalSmith/ExactID/EID_LingamDirectionMinOrderV1_Research/Basic/World.lean#L90}{world assumptions}.
CausalSmith, CSWP-2026-005, 2026.

\bibitem{CSinterior}
J.~Tan.
\href{https://github.com/Jiyuan-Tan/CausalSmith/blob/cf971ab5b76aa4202073c54a22a20c810a886aff/Causalean/Stat/MomentProblems/TruncatedCumulantInterior.lean#L100}{Truncated cumulant interior}.
Causalean, 2026.

\bibitem{Tan}
J.~Tan and V.~Syrgkanis.
CausalSmith: A formally grounded, self-improving agentic framework for automated research in causal inference.
\arx{2607.22511}, 2026.

\bibitem{DLMF}
N.~M.~Temme.
\href{https://dlmf.nist.gov/3.3#i}{Interpolation} and
\href{https://dlmf.nist.gov/3.5#v}{quadrature}.
\emph{NIST Digital Library of Mathematical Functions}, \S\S3.3(i), 3.5(v).

\bibitem{Tram24}
D.~Tramontano, Y.~Kivva, S.~Salehkaleybar, M.~Drton and N.~Kiyavash.
\href{https://proceedings.mlr.press/v235/tramontano24a.html}{Causal effect identification in LiNGAM models with latent confounders}.
\emph{ICML}, PMLR 235, pp.~48468--48493, 2024.

\bibitem{Tram25}
D.~Tramontano, Y.~Kivva, S.~Salehkaleybar, N.~Kiyavash and M.~Drton.
\href{https://proceedings.mlr.press/v267/tramontano25a.html}{Causal effect identification in lvLiNGAM from higher-order cumulants}.
\emph{ICML}, PMLR 267, pp.~59924--59944, 2025.

\bibitem{Wang}
K.~Wang and A.~Seigal.
\href{https://doi.org/10.3150/25-BEJ1929}{Identifiability of overcomplete independent component analysis}.
\emph{Bernoulli} 32(3), pp.~1713--1736, 2026.
See also \arx{2401.14709}.

\bibitem{WD20}
Y.~S.~Wang and M.~Drton.
\href{https://doi.org/10.1093/biomet/asz055}{High-dimensional causal discovery under non-Gaussianity}.
\emph{Biometrika} 107(1), pp.~41--59, 2020.

\bibitem{WD23}
Y.~S.~Wang and M.~Drton.
\href{https://jmlr.org/papers/v24/21-1329.html}{Causal discovery with unobserved confounding and non-Gaussian data}.
\emph{Journal of Machine Learning Research} 24(271), pp.~1--61, 2023.

\end{thebibliography}
\end{document}